\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage[margin=2cm,bottom=2.5cm]{geometry}
\usepackage{parskip}
\usepackage{paralist}

\numberwithin{equation}{section}
\swapnumbers
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{claim}[equation]{Claim}

\newcommand{\la}{\lambda}
\newcommand{\sharpP}{\textup{\#P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\WV}{\mathrm{WV}}
\newcommand{\HWV}{\mathrm{HWV}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\sP}{\#\mathrm{P}}
\newcommand{\abar}{\overline a}

\title{All Kronecker coefficients are stable plethysm coefficients}

\author{Christian Ikenmeyer}

\usepackage{titling}
\begin{document}
\raggedbottom

\maketitle

\begin{abstract}
We study plethysm coefficients in symmetric powers of symmetric powers (plethysm coefficients in the sense of Stanley's Problem 9) and their stable limits.
We show that all Kronecker coefficients are such stable plethysm coefficients.
The proof combines Nwabuisi's recent result that all Kronecker coefficients are cubic plethysm coefficients with the fixed-degree version of our new result that all plethysm coefficients are stable plethysm coefficients.
Our result implies that if one finds a sign-free combinatorial interpretation of the stable plethysm coefficients, then one also gets a sign-free combinatorial interpretation of the Kronecker coefficients.

It also readily follows that deciding the positivity of stable plethysm coefficients is NP-hard, and computing them is GapP-complete.
\end{abstract}


The proofs in this paper were found by ChatGPT 6.2 Astra.
The author and ChatGPT 6.2 Astra then rewrote the proofs.
The author has verified all steps.

\section{Notation}
A partition \(\lambda\vdash n\) is a weakly decreasing sequence of nonnegative integers
with sum \(|\lambda|=n\). We identify partitions that differ only by trailing zeros.
Write \(\ell(\lambda)\) for the number of positive parts, \((k^r)\) for \(r\) parts equal to \(k\), and simply \(k\) for the one-row
partition \((k)\). We add partitions entrywise. For \(N-|\rho|\ge\rho_1\), put
\(\rho_{[N]}=(N-|\rho|,\rho)\).

All vector spaces are over \(\mathbb C\). The Schur module \(S_\lambda E\) is the
irreducible polynomial \(\GL(E)\)-representation of highest weight \(\lambda\) if
\(\ell(\lambda)\le\dim E\), and is zero otherwise. In particular,
\(S_k E=\Sym^k E\) and \(S_{(1^k)}E=\bigwedge^k E\).
The plethysm coefficient
\(a_\lambda(d[m])\) is the multiplicity of \(S_\lambda E\) in
\(S_d(S_m E)\) for \(\dim E\ge\ell(\lambda)\). It is independent of this choice of \(E\).
For $\ell(\lambda)>d$ we have $a_\lambda(d[m])=0$.

For a partition \(\rho\), the \emph{stable plethysm coefficient} is defined as
\begin{equation}\label{eq:stable-definition}
  \abar_\rho=a_{\rho_{[MD]}}(D[M])
  \qquad\bigl(M,D\ge1,\ M,D\ge|\rho|,\ MD-|\rho|\ge\rho_1\bigr).
\end{equation}
The right-hand side is independent of \(M\) and \(D\) in this range \cite[\S4.3, paragraph preceding Theorem~4.3.1]{Man}. See \cite[Theorem~A]{BP} for a proof using the partition algebra.

\section{The main theorem}
Let \(m,d\ge1\) and \(\lambda\vdash md\), $\ell(\lambda)\leq d$. Put
\begin{equation}\label{eq:tail}
 b=\binom{m+d}{m-1},\qquad h=\binom{m+d}{m}-1,\qquad
 \tau_{m,d}(\lambda)=
 (\lambda_1+b+2,\ldots,\lambda_d+b+2,1^h)\end{equation}
 
\begin{theorem}[Main Theorem]\label{thm:main}
For every \(\lambda\vdash md\), $\ell(\lambda)\leq d$, we have
\[
 a_\lambda(d[m])=\abar_{\tau_{m,d}(\lambda)}.
\]
\end{theorem}
We remark without proof that the statement is also true for $\ell(\lambda)>d$, which is a statement about vanishing of some stable plethysm coefficients.

\section{Kronecker coefficients and computational complexity}
In this section we list the computational complexity consequences of the main result.

We use the unary encoding for numbers, and we encode a partition of $n$ with $n$ symbols from a finite alphabet.
A function is in \(\sP\) if it
counts polynomial-length witnesses that a polynomial-time
algorithm accepts when given the input and the witness, see e.g., \cite{IP}.

For partitions $\la,\mu,\nu\vdash n$ let $g(\la,\mu,\nu) := \dim([\la]\otimes[\mu]\otimes[\nu])^{\mathfrak S_n}$ denote the Kronecker coefficient, where $[\la]$ is the Specht module, i.e., the irreducible representation of $\mathfrak S_n$ of type~$\la$.

We consider the following computational problems from algebraic combinatorics, for which the memberships in the class \#P are open questions.
\begin{compactitem}
\item $\textsf{Pleth}(\la,d,m) = a_\la(d[m])$, which is Problem~9 in \cite{Sta}.
\item $\textsf{StablePleth}(\la) = \overline{a}_\la.$
\item $\textsf{CubicPleth}(\la,d) = a_\la(d[3])$.
\item $\textsf{Kron}(\la,\mu,\nu) = g(\la,\mu,\nu)$, which is Problem~10 in \cite{Sta}.
\item $\textsf{CharRowSum}(\la)= \sum_{\nu}g(\nu,\nu,\la)$, see e.g.\ \cite[\S4]{IS}, which is Problem~12 in \cite{Sta}.
\end{compactitem}

If we set $m=3$ in our main result, then $|\la|$ and $|\tau_{3,|\la|/3}(\la)|$ are polynomially related, i.e., differ only by a polynomially bounded blowup.
This implies that if $\textsf{StablePleth}\in\sharpP$, then also $\textsf{CubicPleth}\in\sharpP$.
With our paper, the implications among the potential \#P memberships are now as follows.
\[
\textsf{Pleth}\in\sharpP
\ \Rightarrow \ 
\textsf{StablePleth}\in\sharpP
\ \stackrel{\textup{this paper}}{\Rightarrow} \ 
\textsf{CubicPleth}\in\sharpP
\ \stackrel{\footnotesize\cite{Nwabuisi}}{\Rightarrow} \ 
\textsf{Kron}\in\sharpP
\ \Rightarrow \ 
\textsf{CharRowSum}\in\sharpP.
\]
One can replace the Kronecker coefficients in this chain of implications with their stable limit, the so-called reduced Kronecker coefficients, because these two problems are known to be equivalent \cite{IPreducedkron}.
It is theoretically possible that $\textup{\textsf{StablePleth}}\in\sharpP$ while $\textup{\textsf{Pleth}}\notin\sharpP$.

The fact that nonzeroness of $\textsf{StablePleth}$ is NP-hard to decide follows from the fact that the nonzeroness of $\textsf{CubicPleth}$ is NP-hard to decide \cite{FI}.
Analogously, the fact that $\textsf{StablePleth}$ is \#P-hard to compute follows from the fact that $\textsf{CubicPleth}$ is \#P-hard to compute \cite{FI}.

$\textsf{StablePleth}\in\textup{GapP}$ follows from the fact that $\textsf{Pleth}\in\textup{GapP}$ \cite{FI} and that the stable range is attained sufficiently early.
Together with the \#P-hardness of \textsf{StablePleth}, this gives the GapP-completeness of \textsf{StablePleth}.

\section{Preliminaries}
Fix an ordered basis of a vector space \(E\) of dimension \(s\).
For a polynomial \(\GL(E)\)-representation \(X\), write \(\WV_{\GL(E),\eta}(X)\) for the
space of vectors that \(\mathrm{diag}(t_1,\ldots,t_s)\) rescales with
\(t_1^{\eta_1}\cdots t_s^{\eta_s}\) for all \(t_i\in\mathbb C^\times\).
Let \(U_E\) be the upper triangular matrices with ones on the diagonal.
For a subspace \(Y\subseteq X\), write \(Y^{U_E}\) for the vectors in \(Y\) fixed
by every element of \(U_E\) acting on \(X\). The highest weight vectors of weight
\(\eta\) form the space \(\HWV_{\GL(E),\eta}(X)=\WV_{\GL(E),\eta}(X)^{U_E}\), where we pad partitions
with zeros to length \(s\). Highest weight theory gives
\begin{equation}\label{eq:hwv}
 \textup{the multiplicity of \(S_\eta E\) in \(X\) \ equals \ \(\dim\HWV_{\GL(E),\eta}(X)\).}
\end{equation}
Write \(\det E=\bigwedge^{s}E\). Since \(U_E\) fixes this line, for integers \(b\ge0\) we have
\begin{equation}\label{eq:det-shift}
 \dim\HWV_{\GL(E),\eta+(b^s)}\bigl((\det E)^b\otimes X\bigr)=\dim\HWV_{\GL(E),\eta}(X).
\end{equation}
Let \(V\) have dimension \(d\), and let \(B_r\) have ordered basis \(z_1,\ldots,z_r\).
For a polynomial representation \(X\) of \(\GL(V\oplus B_r)\), let
$\WV_{\GL(B_r),(1^r)}(X)$
denote the space of vectors of \(B_r\)-weight \((1^r)\),
and let 
$X^{\det_r}$
denote the linear subspace of $\WV_{\GL(B_r),(1^r)}(X)$
on which every permutation of the
\(z_i\) acts by its sign. This is a \(\GL(V)\)-module. It is the multiplicity
space of \(\det B_r\) on restriction to \(\GL(V)\times\GL(B_r)\).
Indeed, for such a vector \(y\), the polynomial \(g\mapsto gy\) is multilinear
in the columns of \(g\in\GL(B_r)\) by its weight, and alternating by the
permutation condition. Hence \(gy=(\det g)y\).

\section{Proof of the main theorem}
A skew diagram \(\rho/\nu\) is called a \emph{vertical \(r\)-strip} if it consists of \(r\)
boxes in distinct rows. As \(\GL(V)\)-representations we have
\begin{equation}\label{eq:pieri}
 \bigl(S_\rho(V\oplus B_r)\bigr)^{\det_r}\cong
 \bigoplus_{\substack{\ell(\nu)\le d\\ \rho/\nu\text{ a vertical }r\text{-strip}}} S_\nu V.
\end{equation}
\begin{proof}[Proof of \eqref{eq:pieri}]
First restrict \(S_\rho(V\oplus B_r)\) to the block diagonal subgroup
\(\GL(V)\times\GL(B_r)\). The direct-sum formula for Schur modules
\cite[\S6.1, Exercise~6.11(a), pp.~79--80]{FH} gives
\begin{equation}\label{eq:block-restriction}
 S_\rho(V\oplus B_r)\cong
 \bigoplus_{\substack{|\nu|+|\beta|=|\rho|\\\ell(\nu)\le d,\ \ell(\beta)\le r}}
 c^\rho_{\nu,\beta}\,\bigl(S_\nu V\otimes S_\beta B_r\bigr),
\end{equation}
where \(c^\rho_{\nu,\beta}\) is the Littlewood--Richardson coefficient.
Since \(\GL(B_r)\) acts trivially on \(S_\nu V\), we have
\begin{equation}\label{eq:det-summand}
 \bigl(S_\nu V\otimes S_\beta B_r\bigr)^{\det_r}
 = S_\nu V\otimes\bigl(S_\beta B_r\bigr)^{\det_r}
 = \begin{cases}
     S_\nu V\otimes\det B_r,&\beta=(1^r),\\
     0,&\text{otherwise}.
   \end{cases}
\end{equation}
Indeed, a nonzero vector spans a submodule of the irreducible
module \(S_\beta B_r\), so it spans the whole module, which is \(\det B_r\)
exactly when \(\beta=(1^r)\).
Applying \eqref{eq:det-summand} to each summand of \eqref{eq:block-restriction}
gives, as \(\GL(V)\)-representations,
\begin{equation}\label{eq:alt-restriction}
 \bigl(S_\rho(V\oplus B_r)\bigr)^{\det_r}\cong
 \bigoplus_{\substack{|\nu|+r=|\rho|\\\ell(\nu)\le d}}
 c^\rho_{\nu,(1^r)}\,S_\nu V.
\end{equation}
The exterior Pieri rule \cite[\S6.1, (6.9), p.~79]{FH} states that $c_{\nu,{(1^r)}}^\rho=1$ if $\rho/\nu$ is a vertical $r$-strip, and $c_{\nu,{(1^r)}}^\rho=0$ otherwise.
Substituting
in \eqref{eq:alt-restriction} proves \eqref{eq:pieri}.
\end{proof}

In the symmetric algebra
\[
 \mathbb S(E)=\Sym\!\left(\bigoplus_{j\ge2}\Sym^j E\right)
\]
give each generator in \(\Sym^j E\) degree \(j\). Write \(\mathbb S_n(E)\) for the
homogeneous component of degree \(n\). Thus a basis vector of \(\mathbb S_n(E)\) is a
product of monomials in the basis vectors of \(E\), each of degree at least two,
with degrees adding up to \(n\).

\begin{claim}[{\cite[Remark~2 following Theorem~4.2.2]{Man}}]\label{cl:stable}
For every \(n\ge0\) and every \(E\),
\[
 \mathbb S_n(E)\cong \bigoplus_{\substack{\rho\vdash n\\\ell(\rho)\le\dim E}}
                      \abar_\rho\, S_\rho E.
\]
\end{claim}

For \(1\le r\le n\), Claim~\ref{cl:stable} and \eqref{eq:pieri} give
\begin{equation}\label{eq:strips}
 \bigl(\mathbb S_n(V\oplus B_r)\bigr)^{\det_r}
 \cong\bigoplus_{\substack{\rho\vdash n\\\ell(\rho)\leq d+r}}\ \bigoplus_{\substack{\ell(\nu)\le d\\
                   \rho/\nu\text{ a vertical }r\text{-strip}}} \abar_\rho\,S_\nu V.
\end{equation}
Note that the condition $\ell(\rho)\leq d+r$ in the first sum is a vacuous condition, because the inner sum requires
$\ell(\nu)\leq d$ and $\rho$ has at most $r$ more rows than $\nu$, because $\rho/\nu$ is a vertical $r$-strip.

\begin{claim}\label{cl:alternating}
Let \(A=\bigoplus_{j\ge1}\Sym^j V\), graded by \(j\). As \(\GL(V)\)-representations,
\[
 \bigl(\mathbb S_n(V\oplus B_r)\bigr)^{\det_r}
 \cong\bigl(\mathbb S(V)\otimes\bigwedge\nolimits^r A\bigr)_{n-r},
\]
where the subscript counts the total degree in \(V\).
\end{claim}
\begin{proof}
Choose a basis of \(V\). In a basis monomial of \(\mathbb S_n(V\oplus B_r)\) of
\(B_r\)-weight \((1^r)\), each \(z_i\) occurs exactly once.
For homogeneous \(g\in\Sym(V\oplus B_r)\) of degree
at least two, write \([g]\) for the corresponding generator of \(\mathbb S(V\oplus B_r)\).
We construct the claim's isomorphism from right to left. 
Fix an order on the basis monomials of \(A\). For \(f_1<\cdots<f_r\) and a
basis monomial \(P\in \mathbb S(V)\)
satisfying \(\deg P+\sum_{i=1}^r\deg f_i=n-r\), define the linear map
$\bigl(\mathbb S(V)\otimes\textstyle\bigwedge^r A\bigr)_{n-r}
\longrightarrow
\bigl(\mathbb S_n(V\oplus B_r)\bigr)^{\det_r}$ on these basis vectors by
\begin{equation}\label{eq:wedge-map}
 P\otimes(f_1\wedge\cdots\wedge f_r)\longmapsto
 \sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,P\,[z_{\pi(1)}f_1]\cdots[z_{\pi(r)}f_r].
\end{equation}
To check well-definedness, observe that each summand has total degree \(n\)
and contains each \(z_i\) exactly once. A permutation \(\sigma\) of the \(z_i\)
reindexes the sum by \(\pi\mapsto\sigma\pi\) and multiplies it by \(\sgn(\sigma)\).
Thus the image of each basis vector lies in \(\bigl(\mathbb S_n(V\oplus B_r)\bigr)^{\det_r}\).
It is clear that $f_1<\cdots<f_r$ is not needed in \eqref{eq:wedge-map}, because swapping $f_i$ and $f_j$ on the left-hand side gives a sign change on the right-hand side.

To prove bijectivity, we give bases on both sides indexed by the same pairs
\((P,\mathbf f)\). Here \(P\) is a basis monomial of \(\mathbb S(V)\) and
\(\mathbf f=(f_1,\ldots,f_r)\) is an increasing tuple of basis monomials of \(A\)
with \(\deg P+\sum_{i=1}^r\deg f_i=n-r\). Put
\[
 \begin{aligned}
 e_{P,\mathbf f}&=P\otimes(f_1\wedge\cdots\wedge f_r),\\
 b_{P,\mathbf f}&=\sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,
                     P[z_{\pi(1)}f_1]\cdots[z_{\pi(r)}f_r].
 \end{aligned}
\]
The \(e_{P,\mathbf f}\) form the tensor product basis of
\(\bigl(\mathbb S(V)\otimes\bigwedge^r A\bigr)_{n-r}\).
We show that the \(b_{P,\mathbf f}\) form a basis of
\(\bigl(\mathbb S_n(V\oplus B_r)\bigr)^{\det_r}\).
For linear independence, observe that the $b_{P,\mathbf f}$ are nonzero and have pairwise disjoint supports.

For spanning, let \(v\in\bigl(\mathbb S_n(V\oplus B_r)\bigr)^{\det_r}\).
By definition, \(\pi v=\sgn(\pi)v\) for every \(\pi\in\mathfrak S_r\), so
\(\sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,\pi v=r!v\).
Thus it suffices to show that \(\sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,\pi u\)
lies in the image for each basis monomial \(u\) of \(B_r\)-weight \((1^r)\).
If \(z_i,z_j\) with \(i\ne j\) occur in the same generator or in generators
\([z_i g],[z_j g]\) with the same \(g\), then \((i\,j)\) fixes \(u\)
and \(\sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,\pi u=0\). Otherwise \(u=P\prod_{i=1}^r[z_i g_i]\)
with distinct basis monomials \(g_i\in A\). Each \(\pi\in\mathfrak S_r\) fixes \(V\) pointwise,
so it fixes \(P\) and every \(g_i\). Since \(\pi z_i=z_{\pi(i)}\), we have
\begin{equation}\label{eq:permute-monomial}
 \pi u=(\pi P)\prod_{i=1}^r[(\pi z_i)(\pi g_i)]
      =P\prod_{i=1}^r[z_{\pi(i)}g_i].
\end{equation}
Thus
\[
 P\otimes(g_1\wedge\cdots\wedge g_r)
 \stackrel{\eqref{eq:wedge-map}}{\longmapsto}
 \sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,P\prod_{i=1}^r[z_{\pi(i)}g_i]
 \stackrel{\eqref{eq:permute-monomial}}{=} \sum_{\pi\in\mathfrak S_r}\sgn(\pi)\,\pi u,
\]
which proves spanning.

The map sends \(e_{P,\mathbf f}\) to \(b_{P,\mathbf f}\) for every index
\((P,\mathbf f)\). Hence it is bijective.

It remains to check \(\GL(V)\)-equivariance. The formula is multilinear and alternating in the \(f_i\).
Each \(g\in\GL(V)\) fixes the \(z_i\) and replaces \(P,f_1,\ldots,f_r\)
by \(gP,gf_1,\ldots,gf_r\) on both sides, so the map is \(\GL(V)\)-equivariant.
\end{proof}

Now take \(\tau=\tau_{m,d}(\lambda)\) from \eqref{eq:tail}. For \(1\le r\le|\tau|\), put
\(C_r=\bigl(\mathbb S_{|\tau|}(V\oplus B_r)\bigr)^{\det_r}\).

\begin{claim}\label{cl:top}
\[
 C_r=0\quad(h+d<r\le|\tau|),\qquad
 C_{h+d}\cong (\det V)^b\otimes\bigwedge\nolimits^d(\Sym^{m+1}V).
\]
\end{claim}
\begin{proof}
Let \(H=\bigoplus_{j=1}^m\Sym^j V\). Its monomial basis has size
\(\sum_{j=1}^m\binom{d+j-1}{j}=h\).
In the product of all these monomials, each basis vector of \(V\) occurs
with the same exponent, namely
\[
 \frac1d\sum_{j=1}^m j\binom{d+j-1}{j}
   =\sum_{j=1}^m\binom{d+j-1}{j-1}=b.
\]
Thus the wedge of the monomial basis of \(H\) has \(V\)-degree \(db\) and
\(\det H\cong(\det V)^b\).

A basis wedge \(f_1\wedge\cdots\wedge f_{h+d}\) in \(\bigwedge^{h+d}A\)
has distinct factors from the monomial basis of \(A=\bigoplus_{j\ge1}\Sym^j V\).
Its \(V\)-degree \(\sum_{i=1}^{h+d}\deg f_i\) is smallest precisely when the factors
are all \(h\) basis monomials of \(H\) and any \(d\) distinct basis monomials of \(\Sym^{m+1}V\).
The pure powers of the $d$ many basis vectors of $V$ provide \(d\) distinct choices
in this degree. Hence, the minimum total degree is
\begin{equation}\label{eq:minimum}
 db+d(m+1)=|\tau|-(h+d)
\end{equation}
by \eqref{eq:tail}.
Set \(n=|\tau|\) in Claim~\ref{cl:alternating}. Its left-hand side is \(C_r\)
by definition, and the proof constructs the isomorphism from right to left in \eqref{eq:wedge-map}.
\begin{equation}\label{eq:cr-wedge}
 C_r \stackrel{\mathrm{def}}{=} \bigl(\mathbb S_{|\tau|}(V\oplus B_r)\bigr)^{\det_r}
 \xleftarrow[\sim]{\eqref{eq:wedge-map}}
 \bigl(\mathbb S(V)\otimes\bigwedge\nolimits^r A\bigr)_{|\tau|-r}.
\end{equation}
The source has basis tensors \(P\otimes(f_1\wedge\cdots\wedge f_r)\) with
\(\deg P+\sum_{i=1}^r\deg f_i=|\tau|-r\) by the definition of the tensor product grading.
For \(r=h+d\), this gives
\[
 0\le\deg P=|\tau|-(h+d)-\sum_{i=1}^{h+d}\deg f_i
 \stackrel{\eqref{eq:minimum}}{\le}0.
\]
Thus \(P=1\), the only basis monomial of \(\mathbb S_0(V)=\mathbb C\).
Subtracting \(\deg P\) from the total \(V\)-degree specified by the subscript
in Claim~\ref{cl:alternating} gives
\[
 \deg_V(f_1\wedge\cdots\wedge f_{h+d})
 =\sum_{i=1}^{h+d}\deg f_i
 =|\tau|-(h+d)-\deg P
 \stackrel{P=1}{=}|\tau|-(h+d).
\]
This is the minimum in \eqref{eq:minimum}.
Order the basis monomials of \(A\) by increasing degree, with any fixed order
within each degree. Let \(p_1<\cdots<p_h\) be the basis monomials of \(H\).
Then \(p_1\wedge\cdots\wedge p_h\) spans the line \(\det H=\bigwedge^h H\).
For basis monomials \(g_1<\cdots<g_d\) of \(\Sym^{m+1}V\), the map
\(u\otimes w\mapsto 1\otimes(u\wedge w)\) takes the form
\begin{equation}\label{eq:minimum-wedge-map}
 (p_1\wedge\cdots\wedge p_h)\otimes(g_1\wedge\cdots\wedge g_d)
 \longmapsto
 1\otimes(p_1\wedge\cdots\wedge p_h\wedge g_1\wedge\cdots\wedge g_d).
\end{equation}
As \(g_1<\cdots<g_d\) vary, the tensors on the left of \eqref{eq:minimum-wedge-map} form a basis of
\(\det H\otimes\bigwedge^d(\Sym^{m+1}V)\).
For \(r=h+d\), every basis tensor on the right-hand side of \eqref{eq:cr-wedge}
has \(P=1\), and its wedge has the minimum degree in \eqref{eq:minimum}.
Thus its first \(h\) wedge factors are \(p_1,\ldots,p_h\), and its last \(d\)
are basis monomials \(g_1<\cdots<g_d\) of \(\Sym^{m+1}V\).
Conversely, every such tuple gives a basis tensor of the required degree
\(db+d(m+1)=|\tau|-(h+d)\) by \eqref{eq:minimum}.
Hence \eqref{eq:minimum-wedge-map} is bijective on the two bases, with inverse
\[
 1\otimes(p_1\wedge\cdots\wedge p_h\wedge g_1\wedge\cdots\wedge g_d)
 \longmapsto
 (p_1\wedge\cdots\wedge p_h)\otimes(g_1\wedge\cdots\wedge g_d).
\]
The linear map in \eqref{eq:minimum-wedge-map} is \(\GL(V)\)-equivariant because
\(M\bigl(1\otimes(u\wedge w)\bigr)=1\otimes(Mu\wedge Mw)\) for every \(M\in\GL(V)\).
Thus \eqref{eq:minimum-wedge-map} gives the \(\GL(V)\)-isomorphism
\begin{equation}\label{eq:minimum-wedge-isomorphism}
 \det H\otimes\bigwedge\nolimits^d(\Sym^{m+1}V)
 \xrightarrow[\sim]{\eqref{eq:minimum-wedge-map}}
 \bigl(\mathbb S(V)\otimes\bigwedge\nolimits^{h+d}A\bigr)_{|\tau|-(h+d)}.
\end{equation}
The \(\GL(V)\)-isomorphism in Claim~\ref{cl:top} is given by
\begin{eqnarray*}
 C_{h+d}
 &\stackrel{\eqref{eq:cr-wedge}}{=}&
 \bigl(\mathbb S_{|\tau|}(V\oplus B_{h+d})\bigr)^{\det_{h+d}}\\
 &\xleftarrow[\sim]{\eqref{eq:wedge-map}}&
 \bigl(\mathbb S(V)\otimes\bigwedge\nolimits^{h+d}A\bigr)_{|\tau|-(h+d)}\\
 &\xleftarrow[\sim]{\eqref{eq:minimum-wedge-isomorphism}}&
 \det H\otimes\bigwedge\nolimits^d(\Sym^{m+1}V)\\
 &\stackrel{\det H\cong(\det V)^b}{\cong}&
 (\det V)^b\otimes\bigwedge\nolimits^d(\Sym^{m+1}V).
\end{eqnarray*}
For \(r>h+d\), any \(r\) distinct monomials have total degree greater than
\(|\tau|-(h+d)\). Since \(|\tau|-r<|\tau|-(h+d)\), the right-hand side of
\eqref{eq:cr-wedge} is zero, so \(C_r=0\).
\end{proof}

\begin{claim}\label{cl:strip}
Put \(\eta=(\tau_1-1,\ldots,\tau_d-1)=\lambda+((b+1)^d)\). Then
\[
 \dim\HWV_{\GL(V),\eta}(C_{h+d})=\abar_\tau.
\]
\end{claim}
\begin{proof}
Set \(n=|\tau|\) and \(r=h+d\) in \eqref{eq:strips}.
We show that only one summand can survive when taking highest weight vectors of weight $\eta$ in \eqref{eq:strips}, namely with $\rho=\tau$.
Each \(S_\nu V\) in the
inner sum has highest weight \(\nu\), so only the terms with \(\nu=\eta\)
contribute to \(\dim\HWV_{\GL(V),\eta}(C_{h+d})\) by \eqref{eq:hwv}.
For each contributing \(\rho\), we therefore have \(\abar_\rho>0\), and \(\rho/\eta\) has \(h+d\) boxes in
distinct rows, so \(\ell(\rho)\ge h+d\). For \(d<i\le\ell(\rho)\), we have
\(\eta_i=0\) by the definition of \(\eta\) in Claim~\ref{cl:strip}.
All \(\rho_i\) boxes in row \(i\) therefore belong to the vertical strip
\(\rho/\eta\), which has at most one box in each row. Thus \(\rho_i=1\).
Removing one box from every positive row of \(\rho\) leaves a partition \(\nu\)
of length at most~\(d\). Since \(\rho/\nu\) is a vertical \(\ell(\rho)\)-strip
and \(\abar_\rho>0\), \eqref{eq:strips} gives a nonzero summand \(S_\nu V\)
in \(C_{\ell(\rho)}\). By Claim~\ref{cl:top}, every nonzero \(C_r\) satisfies \(r\le h+d\). Applying this bound to \(C_{\ell(\rho)}\) gives
\[
 h+d
 \ \stackrel{\rho/\eta\text{ has }h+d\text{ distinct rows}}{\le}\ \ell(\rho)
 \ \stackrel{\text{Claim~\ref{cl:top}}}{\le}\ h+d .
\]
Hence \(\ell(\rho)=h+d\), and \(\rho/\eta\) removes one box
from every row, giving \(\rho=\tau\). Conversely \(\tau/\eta\) is a vertical
\((h+d)\)-strip, hence
\eqref{eq:strips} and \eqref{eq:hwv} give the stated multiplicity.
\end{proof}

\begin{claim}[{\cite[Theorem~1A]{New}, \cite[(1.6)]{dBPW}}]\label{cl:column}
For \(\lambda\vdash md\) with \(\ell(\lambda)\le d\),
\[
 \dim\HWV_{\GL(V),\lambda+(1^d)}\bigl(\bigwedge\nolimits^d(\Sym^{m+1}V)\bigr)
 =\dim\HWV_{\GL(V),\lambda}\bigl(\Sym^d(\Sym^m V)\bigr).
\]
\end{claim}

\subsection*{Putting the pieces together}
For \(\ell(\lambda)\le d\),
\begin{eqnarray*}
 \abar_{\tau_{m,d}(\lambda)}
 &\stackrel{\text{Claim~\ref{cl:strip}}}{=}& \dim\HWV_{\GL(V),\eta}(C_{h+d})\\
 &\stackrel{\text{Claim~\ref{cl:top}}}{=}&
 \dim\HWV_{\GL(V),\eta}\bigl((\det V)^b\otimes\bigwedge\nolimits^d(\Sym^{m+1}V)\bigr)\\
 &\stackrel{\eqref{eq:det-shift}}{=}&
 \dim\HWV_{\GL(V),\lambda+(1^d)}\bigl(\bigwedge\nolimits^d(\Sym^{m+1}V)\bigr)\\
 &\stackrel{\text{Claim~\ref{cl:column}}}{=}&
 \dim\HWV_{\GL(V),\lambda}\bigl(\Sym^d(\Sym^m V)\bigr)\\
 &\stackrel{\eqref{eq:hwv}}{=}& a_\lambda(d[m]).
\end{eqnarray*}
This proves Theorem~\ref{thm:main}.

\bibliographystyle{alpha}
\bibliography{lit}

{\renewcommand{\thefootnote}{}\footnotetext{
CI: University of Warwick, UK. \texttt{christian.ikenmeyer@warwick.ac.uk}.
For the purpose of open access, the author has applied a Creative Commons Attribution (CC-BY) license to any Author Accepted Manuscript version arising from this submission.}}

\end{document}